\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{booktabs,array}
\usepackage{needspace}
\definecolor{ink}{HTML}{184D63}
\definecolor{minusc}{HTML}{B4472E}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Spin-glass order and percolation of two-replica clusters in the half-plane},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, spin glass, half-plane, percolation, replica overlap, Chayes-Machta-Redner representation}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\bP}{\mathbf P}
\newcommand{\bE}{\mathbf E}
\newcommand{\cG}{\mathcal G}

\newcommand{\cT}{\mathcal T}
\newcommand{\gr}{\mathfrak g}

\newcommand{\HH}{\mathbb H}
\newcommand{\fl}[1]{\overline{#1}}
\newcommand{\1}{\mathbf 1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\title{\bfseries Spin-glass order and percolation\\ of two-replica clusters in the half-plane}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 24, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25596361}}
\begin{document}
\maketitle
\begin{abstract}
We consider the Edwards--Anderson Ising spin glass on the half-plane with a free boundary row and no field, at any positive temperature. The couplings are independent with a common law, which is arbitrary. By an earlier result of the author, the Gibbs states of boxes with periodic sides and a free top converge in probability to one pure state or to an equal mixture of two pure states related by the global spin flip. We prove that the following statements are equivalent: the limit is a mixture of two different pure states; the clusters of constant overlap of two replicas percolate; the blue clusters of the Chayes--Machta--Redner representation percolate; the averages of the squared two-point function, over the couplings and along the boundary row, do not tend to zero. If they hold, there is exactly one infinite overlap cluster and exactly one infinite blue cluster, and otherwise there is none. The question of how spin-glass order is reflected in the percolation of two-replica clusters was studied by Machta, Newman and Stein, who proposed a difference between the densities of the infinite clusters as the signature. In the half-plane there is at most one infinite cluster of each kind, so percolation alone is a signature. We do not decide whether the spin glass orders at any positive temperature. In the half-plane the results replace this question by one about percolation. They do not apply to the full plane.
\end{abstract}

\section{Introduction}

\subsection{Setting}

Let \(\HH=\Z\times\{0,1,2,\dots\}\) with nearest-neighbour edges \(E(\HH)\). We write sites as \((x,y)\), call \(y\) the height and the sites with \(y=0\) the bottom row. The couplings \(J=(J_e)_{e\in E(\HH)}\) are independent and identically distributed (i.i.d.)\ real random variables with law \(\nu\), and \(0<\beta<\infty\) is fixed. For a finite set \(\Delta\subset\HH\) and a configuration \(\tau\in\{-1,1\}^{\HH}\) let
\begin{equation}\label{eq:spec}
 \gamma_{\Delta,J}(\sigma_\Delta\mid\tau)=\frac1Z\exp\Bigl(\beta\sum_{\{u,v\}\cap\Delta\neq\emptyset}J_{uv}\sigma_u\sigma_v\Bigr),\qquad \sigma=\tau\text{ off }\Delta .
\end{equation}
There is no field, and the bottom row is free. Let \(\cG_J\) be the set of Gibbs states, that is, of the probability measures on \(\{-1,1\}^{\HH}\) which satisfy the DLR equations for \((\gamma_{\Delta,J})\). Its extreme points are the \emph{pure states}. The image of a state \(\alpha\) under the global flip \(\sigma\mapsto-\sigma\) is written \(\fl\alpha\), and \(\{\alpha,\fl\alpha\}\) is the \emph{flip orbit} of \(\alpha\). We write \(\sigma_A=\prod_{u\in A}\sigma_u\) for finite \(A\subset\HH\), \(\sigma_e=\sigma_u\sigma_v\) for an edge \(e=\{u,v\}\), \(0\) for the site \((0,0)\), and \(\theta\) for the shift by one step along the bottom row, acting on couplings, configurations and measures.

Let \(\Lambda_n=[-n,n]\times[0,2n]\) with free top and bottom and periodic sides, where the edge that joins \((n,y)\) to \((-n,y)\) has the coupling of \(\{(n,y),(n+1,y)\}\), and let \(\Gamma_{n,J}\) be its Gibbs measure. By \cite[Theorem~2]{PeiH} there is a random Gibbs state \(\Gamma_J\in\cG_J\), a measurable function of \(J\), such that \(\Gamma_{n,J}(f)\to\Gamma_J(f)\) in probability for every function \(f\) of finitely many spins, and for almost every \(J\)
\begin{equation}\label{eq:pair}
 \Gamma_J=\tfrac12(\alpha_J+\fl\alpha_J)\qquad\text{with a pure state }\alpha_J .
\end{equation}
Only the flip orbit of \(\alpha_J\) is canonical. We choose the element of the orbit for which the first nonzero number among the \(\alpha_J(\sigma_A)\) with \(|A|\) odd, in a fixed enumeration, is positive. Then \(\alpha_J\) is a measurable function of \(J\). Almost surely \(\Gamma_{\theta J}=\theta\Gamma_J\), so \(\theta\) maps the orbit at \(J\) to the orbit at \(\theta J\), and the event \(\{\alpha_J=\fl\alpha_J\}\) has probability \(0\) or \(1\) by ergodicity.

\emph{Two replicas.} Given \(J\) let \(\sigma\) and \(\sigma'\) be independent with law \(\Gamma_J\), and let \(q_u=\sigma_u\sigma'_u\) be their overlap. An \emph{overlap cluster} is a connected component of \(\{q=1\}\) or of \(\{q=-1\}\) in \(\HH\). In simulations these clusters are used in the algorithm of Houdayer \cite{Ho}.

\emph{Blue clusters.} In the representation of Chayes, Machta and Redner \cite{CMR}, in the form for couplings of both signs \cite[Section~II.B]{MNS}, the edges are coloured, independently given \((J,\sigma,\sigma')\). An edge \(e\) is satisfied by \(\sigma\) if \(J_e\sigma_e>0\). Put \(r_e=e^{-2\beta|J_e|}\). If both replicas satisfy \(e\), it is blue with probability \(1-r_e^2\). If exactly one does, it is red with probability \(1-r_e\). In all other cases \(e\) is closed. A \emph{blue cluster} is a connected component of the graph with vertex set \(\HH\) formed by the blue edges. An edge that is satisfied by both replicas has the same overlap at its two ends, so every blue cluster is contained in an overlap cluster.

Let \(\bP\) be the joint law of \(J\), the two replicas and the colours. It is invariant under \(\theta\). We say that clusters \emph{percolate} if with positive probability one of them is infinite.

\subsection{Results}

\Needspace{12\baselineskip}
\begin{theorem}\label{th:main}
Let the couplings be i.i.d.\ with an arbitrary law \(\nu\) on \(\R\), and let \(0<\beta<\infty\). The following are equivalent.
\begin{enumerate}
\item[\textup{(a)}] Almost surely \(\alpha_J\neq\fl\alpha_J\).
\item[\textup{(b)}] The overlap clusters percolate.
\item[\textup{(c)}] The blue clusters percolate.
\item[\textup{(d)}] The averages \(\frac1n\sum_{s=1}^n\E\bigl[\Gamma_J(\sigma_{0}\sigma_{(s,0)})^2\bigr]\) do not tend to \(0\) as \(n\to\infty\).
\end{enumerate}
If they hold, then almost surely there is exactly one infinite overlap cluster and exactly one infinite blue cluster. If they do not hold, then almost surely there is no infinite cluster of either kind. The averages in \textup{(d)} always converge, and their limit is \(\bigl(\E[\alpha_J(\sigma_0)^2]\bigr)^2\).
\end{theorem}

There is no condition on \(\nu\). Diluted couplings, whose law has an atom at \(0\), and constant couplings are included. The number \(\E[\alpha_J(\sigma_0)^2]\) is the Edwards--Anderson order parameter \cite{EA} of the bottom row. So the order that is detected by the clusters is also visible at the boundary. If (a) holds, the overlap on the infinite cluster is \(1\) if both replicas are in the same pure state, and \(-1\) otherwise.

The uniqueness of the infinite overlap cluster holds more generally. Consider the assumptions
\begin{enumerate}
\item[(H1)] the law of \(J\) is invariant under \(\theta\);
\item[(H2)] \(\sup_{e}\Prob(|J_e|>R)\to0\) as \(R\to\infty\).
\end{enumerate}

\Needspace{8\baselineskip}
\begin{theorem}\label{th:one}
Let \(0<\beta<\infty\).
\begin{enumerate}
\item[\textup{(i)}] Assume \textup{(H1)} and \textup{(H2)}. Let \((J,\alpha,\alpha')\) be random with a law invariant under \(\theta\) and with \(\alpha,\alpha'\in\cG_J\) almost surely, and let \((\sigma,\sigma')\) have the law \(\alpha\otimes\alpha'\) given \((J,\alpha,\alpha')\). Then almost surely there is at most one infinite overlap cluster.
\item[\textup{(ii)}] Let \(J\) be i.i.d. Then \(\bP\)-almost surely there is at most one infinite blue cluster.
\end{enumerate}
\end{theorem}

In (i) the clusters of both signs are counted together, so two infinite clusters with opposite overlap do not coexist either. In (i) the states need not be pure. If they are pure and \(\alpha'\notin\{\alpha,\fl\alpha\}\), then infinite overlap clusters of both signs exist \cite[Section~3, Step~1]{PeiH}, which (i) excludes. So (i) contains \cite[Theorem~1]{PeiH}. Steps~0 and~2 to~6 of the proof there do not use that the states are pure. If one starts them from the assumption that infinite clusters of both signs occur together with positive probability, they already exclude two infinite clusters with opposite overlap. New in (i) is the case of equal overlap. The proof below does not pass to a limit on \(\Z^2\).

Theorem~\ref{th:main} can be stated for finite boxes. Let \(\bP_n\) be the law of \(J\), two independent samples of \(\Gamma_{n,J}\) and their colours, and let \(\{0\leftrightarrow r\}\) be the event that \(0\) is joined to a site of \([-r,r]\times[0,r]\) with \(|x|=r\) or \(y=r\) by a path in this box that belongs to one overlap cluster, or to one blue cluster.

\begin{corollary}\label{co:finite}
Let the couplings be i.i.d. For either kind of clusters the limit
\[
 \vartheta=\lim_{r\to\infty}\lim_{n\to\infty}\bP_n(0\leftrightarrow r)
\]
exists, and \textup{(a)} holds if and only if \(\vartheta>0\). For blue clusters, and hence for overlap clusters, \(\vartheta\ge\E|\alpha_J(\sigma_0)|\).
\end{corollary}

\subsection{What the results do not say}

\begin{itemize}
\item They do not decide whether the statements in Theorem~\ref{th:main} hold or fail for a spin glass. For symmetric couplings in two dimensions numerical work supports a transition at zero temperature only \cite{Fetal}, and in simulations the percolation thresholds of the two-replica clusters move towards zero temperature when the size grows \cite{MW}. We prove nothing in this direction. For constant ferromagnetic couplings and large \(\beta\) the statements hold, by the Peierls argument.
\item They do not concern the full plane \(\Z^2\). There the existence of a pure state that differs from its flip still implies that both kinds of clusters percolate for two samples of it (Lemma~\ref{le:ex}), but we do not know whether percolation implies order (Section~\ref{sec:rem}).
\item They do not include zero temperature, where the finite-energy property that we use fails.
\end{itemize}

\subsection{Earlier work}

Section and theorem numbers of papers with an arXiv number refer to the arXiv versions.

\emph{Percolation and spin-glass order.} Newman and Stein \cite[Section~4]{NS07} proposed the percolation of the edges that are occupied in both of two independent Fortuin--Kasteleyn (FK) configurations as a sufficient condition for several Gibbs states. Machta, Newman and Stein \cite{MNS,MNS2} studied how spin-glass order appears in the percolation of clusters defined by two replicas. In \cite[Section~II.C]{MNS} they explain that broken flip symmetry follows if one blue cluster has a strictly larger density than all others, and that a relation between the overlap and the densities of the infinite clusters is harder to prove for short-range models. Their simulations of small systems in three dimensions suggest that two clusters of equal density percolate already above the transition temperature, and that order appears as a difference of their densities. In the last paragraph of \cite[Section~V]{MNS} they speculate that two dimensions do not in general leave room for two disjoint infinite clusters. If order appears as two infinite clusters of different density, this would help to explain why there is no order with broken flip symmetry there. Theorem~\ref{th:one} proves in the half-plane that there is no room for two infinite clusters. This alone does not exclude order, as the ferromagnet at low temperature shows. By Theorem~\ref{th:main}, order in the half-plane would appear as one infinite cluster. This agrees with the criterion in \cite[Section~II.C]{MNS}, since there is then no second infinite cluster. M\"unster and Weigel \cite[Section~V]{MW} already remark in their study of two dimensions that a single largest percolating blue cluster would imply broken symmetry.

\emph{Equivalences and implications.} For ferromagnets in arbitrary fields Chayes, Machta and Redner \cite[Theorem~3]{CMR} proved that the limiting state is unique if and only if certain two-replica clusters do not percolate. Percolation there means percolation for some boundary condition. Both directions of their proof use the FKG inequality, which is not available here. For spin glasses the direction from order to percolation was considered by Gandolfi \cite[Section~4]{Ga}. His Theorem~4.3 states for \(\pm J\) couplings that the Gibbs state is almost surely unique if, for all boundary conditions, there is no infinite blue cluster on which the replicas differ. He suggested that planarity might be used to exclude such clusters. That (a) implies (b) also follows directly from the theorem of van den Berg \cite{vdB} on disagreement percolation. Our proof that (a) implies (c) uses an exchange of the two replicas, which appears in \cite{CMR} and \cite{Ga} in finite volume. The version for two arbitrary Gibbs states is \cite[Observation~8.19]{PeiR}, and we repeat its proof.

For periodic limits on \(\Z^d\), \(d\ge2\), and i.i.d.\ couplings that take both signs and are not \(0\), parts of the argument are in \cite[Observations~8.21 and~8.22]{PeiR}. A pure state that differs from its flip gives an infinite blue cluster. If the pure state is equal to its flip, infinite blue clusters of the two signs occur together. So exactly one infinite blue cluster implies broken flip symmetry. What is missing on \(\Z^d\) is the bound of one for the total number of infinite clusters. There is at most one of each sign \cite[Theorem~1.9]{Pei2}. We found no earlier version of the equivalence in Theorem~\ref{th:main}.

\emph{Densities.} On \(\Z^d\), for symmetric i.i.d.\ couplings and in periodic limits, the spatial average of the overlap is nonzero with positive probability if and only if the densities of the infinite blue clusters of the two signs differ with positive probability \cite{PeiD}. Recently Gandolfi, Newman and Stein \cite{GNS} characterized the overlap of extremal states for \(\pm J\) couplings on \(\Z^d\) by a difference of densities in a signed FK percolation, in which paths carry the sign of the product of their couplings. They assume that there is at most one infinite FK cluster and that the densities exist. In high dimensions percolation alone is not enough. For symmetric couplings with an exponential moment the blue clusters of both signs percolate in periodic limits at temperatures at which the spin-glass susceptibility, the sum of the averaged squared two-point functions, is finite \cite[Corollary~5.2]{PeiB}.

\emph{The half-plane.} Klausen and Kravitz \cite{KK} considered translation-invariant edge percolation measures on \(\Z^2\) with finitely many infinite clusters. They proved that the restriction to the half-plane has at most one infinite cluster \cite[Lemma~2.3]{KK} and, for ergodic measures, that an infinite cluster and an infinite dual cluster do not occur in the same half-plane \cite[Theorem~1.2]{KK}. Their measures are invariant under all translations of the plane. Here only horizontal translations are available. The setting and the planar counting in Section~\ref{sec:one}, which goes back to Arguin, Damron, Newman and Stein \cite{ADNS} at zero temperature, are taken from \cite{PeiH}.

\subsection{Idea of the proof}\label{sec:idea}

\emph{Order implies percolation.} Let \(\sigma\) and \(\sigma'\) be independent samples of two Gibbs states for the same couplings. On a finite blue cluster on which they differ one can exchange them, without changing the joint law. If all blue clusters on which they differ are finite, the two states agree. Applied to \(\alpha_J\) and \(\fl\alpha_J\) this gives an infinite blue cluster.

\emph{Percolation implies order.} If \(\alpha_J=\fl\alpha_J\), then the overlap and its negative have the same law, and since \(\alpha_J\) is pure an infinite cluster of one sign cannot exist without one of the other sign. So it suffices to show that there is at most one infinite cluster. Suppose that there are two. By finite energy they can be led to the bottom row, at two places that are not too far from each other. By horizontal invariance this happens at a positive density of places. In the half-plane infinite clusters that reach the bottom row separate each other, so there are linearly many of them, and at every height they have the same positive lower bound for their number per unit length. Some of them are then joined by a change in a short horizontal segment, which gives a segment whose removal cuts an infinite cluster into three infinite pieces. By the argument of Burton and Keane \cite{BK} the number of such segments in a rectangle is at most the size of the part of its boundary through which clusters can leave. For a rectangle of width \(N\) and height \(K\) on the bottom row this part has about \(N+2K\) sites, while the expected number of segments is of order \(NK\). This is a contradiction for large \(K\) and larger \(N\).

\emph{Order at the boundary.} If \(\alpha_J(\sigma_0)=0\) almost surely, then changes of finitely many couplings show that all correlations of odd numbers of spins vanish. For constant couplings, which cannot be changed, we use the inequalities of Griffiths, Kelly and Sherman instead.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.46,line cap=round,line join=round]
\begin{scope}
\draw[gray!50,step=1] (-3,0) grid (3,3);
\draw[ink,line width=2pt] (-3,0)--(-3,3);
\draw[ink,line width=2pt] (1,3)--(3,3)--(3,0);
\draw[ink,line width=1.1pt,dashed] (-3,3)--(-3,4)--(-4,4)--(-4,5)--(-3,5)--(-3,6.6);
\draw[ink,line width=1.1pt,dashed] (1,3)--(1,4)--(2,4)--(2,5)--(1,5)--(1,6.6);
\draw[minusc,line width=1.1pt,dotted] (-3,1)--(-5,1)--(-5,6)--(4,6)--(4,2)--(3,2);
\fill[ink] (-3,3) circle (0.17);\node[ink,fill=white,inner sep=1pt,font=\small] at (-2.1,2.5) {$w_1$};
\fill[ink] (1,3) circle (0.17) node[below=3pt,fill=white,inner sep=1pt,font=\small] {$w_2$};
\fill[minusc] (-3,1) circle (0.15) node[right=3pt,fill=white,inner sep=1pt,font=\small] {$s_1$};
\fill[minusc] (3,2) circle (0.15) node[left=3pt,fill=white,inner sep=1pt,font=\small] {$s_2$};
\node[minusc,font=\small,fill=white,inner sep=1pt] at (-1,6) {$\kappa$};
\draw[thick] (-6,-0.5)--(5,-0.5);
\node[font=\small,fill=white,inner sep=1.5pt] at (0,0.95) {$B_k$};
\end{scope}
\begin{scope}[xshift=9.2cm]
\clip (-0.4,-0.9) rectangle (18.6,6.9);
\foreach \a/\b in {0/2.6,3.6/5.9,7.0/9.6,10.7/13.1,14.3/17.4}{
\fill[ink!22] plot[smooth] coordinates {(\a,-0.3) (\a+0.3,1.6) (\a-0.2,3.4) (\a+0.2,5.2) (\a,6.9)} -- plot[smooth] coordinates {(\b,6.9) (\b-0.3,5.2) (\b+0.25,3.4) (\b-0.3,1.6) (\b,-0.3)} -- cycle;}
\draw[minusc,line width=2pt] (4.6,3.4)--(11.9,3.4);
\foreach \x in {4.6,5.2,...,11.9} \fill[minusc] (\x,3.4) circle (0.1);
\draw[thick,densely dashed] (2.6,-0.3)--(2.6,5.4)--(14.0,5.4)--(14.0,-0.3);
\draw[thick] (-0.4,-0.5)--(18.6,-0.5);
\end{scope}
\end{tikzpicture}
\caption{Left: Step~1 of Section~\ref{sec:one} for two infinite clusters with the same overlap. The new values along the boundary of the box \(B_k\) (thick) join them to the bottom row. A path \(\kappa\) (dotted) with the same overlap that connects the two thick parts outside the box would join a neighbour of \(w_1\) to a neighbour of \(w_2\) outside the box, which is excluded. The dashed lines are infinite paths. Right: infinite clusters (grey) at the bottom row separate each other. A change in a horizontal segment (thick) joins at least three of them. In a wide and high rectangle on the bottom row (dashed) there would be more such segments than the sites on its top and its sides allow.}
\label{fig:proof}
\end{figure}

\section{Preliminaries}\label{sec:prelim}

\subsection{Exchange of the replicas}

\begin{lemma}[{\cite[Observation~8.19]{PeiR}}]\label{le:ex}
Fix real couplings \(J\) on a countable, locally finite graph, let \(0<\beta<\infty\), and let \(\alpha,\alpha'\) be two Gibbs states for \(J\). Let \((\sigma,\sigma')\) have the law \(\alpha\otimes\alpha'\), and colour the edges as above. For every bounded function \(f\) of the spins in a finite set \(S\),
\[
 |\alpha(f)-\alpha'(f)|\le2\|f\|_\infty\,\Prob(A_S),
\]
where \(A_S\) is the event that some \(u\in S\) with \(\sigma_u\ne\sigma'_u\) is in an infinite blue cluster.
\end{lemma}
\begin{proof}
If \(A_S\) does not occur, let \(U\) be the union of the blue clusters of those \(u\in S\) with \(\sigma_u\neq\sigma'_u\). This is a finite set, and \(q=-1\) on \(U\). Let \(\Phi\) reverse \(\sigma\) and \(\sigma'\) on \(U\), keep the colours, and be the identity on \(A_S\). It does not change \(q\) and the colours, hence neither \(U\) nor \(A_S\), so it is an involution. If \(A_S\) does not occur, then \(\Phi\) exchanges the restrictions of \(\sigma\) and \(\sigma'\) to \(S\), because \(\sigma=-\sigma'\) on \(U\cap S\) and \(\sigma=\sigma'\) on \(S\setminus U\).

We show that \(\Phi\) preserves the joint law. Fix a finite set \(B\), and let \(E(B)\) be the set of edges with at least one end in \(B\). The colours of the other edges depend only on spins outside \(B\). By the DLR equations for \(\alpha\) and \(\alpha'\), the conditional law of the two configurations in \(B\) and of the colours in \(E(B)\), given all other spins and colours, is proportional to a product over \(e\in E(B)\) of the weights in Table~\ref{tab:w}. On the event \(A_S^c\cap\{U=B\}\) the map \(\Phi\) reverses both replicas in \(B\). For an edge with both ends in \(B\) nothing changes in the table. An edge with exactly one end in \(B\) is not blue, because \(U\) is a union of blue clusters. For this edge \(\Phi\) exchanges the first with the last column and leaves the middle column in place, with the roles of the two replicas exchanged. If \(J_e=0\), the edge stays in the last column. The weights of red and closed do not change. So \(\Phi\) maps \(A_S^c\cap\{U=B\}\) to itself and preserves the law there. There are countably many \(B\).

Hence \(\E[(f(\sigma)-f(\sigma'))\1_{A_S^c}]\) is equal to its negative and vanishes. The expectation on \(A_S\) is at most \(2\|f\|_\infty\Prob(A_S)\) in absolute value.
\end{proof}

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lccc@{}}
\toprule
 & both replicas satisfy \(e\) & exactly one satisfies \(e\) & neither satisfies \(e\)\\
\midrule
blue & \(1-r_e^2\) & \(0\) & \(0\)\\
red & \(0\) & \(r_e(1-r_e)\) & \(0\)\\
closed & \(r_e^2\) & \(r_e^2\) & \(r_e^2\)\\
\bottomrule
\end{tabular}
\caption{Weights of an edge \(e\), relative to \(e^{2\beta|J_e|}\). The columns sum to \(1\), \(r_e\) and \(r_e^2\), the Boltzmann factors of the pair. For \(J_e=0\) neither replica satisfies \(e\), and \(r_e=1\).}
\label{tab:w}
\end{table}

\begin{lemma}\label{le:tail}
Let \(\alpha,\alpha'\) be pure states for the couplings \(J\). Under \(\alpha\otimes\alpha'\) with the colours, each of the events that there is an infinite overlap cluster with \(q=1\), that there is one with \(q=-1\), and that there is an infinite blue cluster has probability \(0\) or \(1\).
\end{lemma}
\begin{proof}
These events do not change if finitely many spins and colours are changed, since the removal of finitely many sites from an infinite connected locally finite graph leaves an infinite component. By \cite[Lemma~7]{PeiH} every event in the tail field of the pair has probability \(0\) or \(1\). This covers the first two events. Given the pair the colours are independent, so by Kolmogorov's law the conditional probability of the third event is \(0\) or \(1\). It does not change if finitely many spins are changed, so it is a tail function of the pair, hence constant.
\end{proof}

\subsection{Local changes of the couplings and finite energy}

For a finite set \(S\) of edges let \(W_J=\exp(\beta\sum_{e\in S}J_e\sigma_e)\).

\begin{lemma}\label{le:change}
Let \(J\) be i.i.d.\ and \(S\) a finite set of edges. There is a random state \(\Gamma^S\), a measurable function of \((J_e)_{e\notin S}\), which is almost surely a Gibbs state for the couplings obtained from \(J\) by setting \(J_e=0\) for \(e\in S\), such that almost surely
\[
 \Gamma_J(f)=\frac{\Gamma^S(fW_J)}{\Gamma^S(W_J)}\qquad\text{for all functions \(f\) of finitely many spins.}
\]
\end{lemma}
\begin{proof}
For large \(n\) let \(\Gamma_n^S\) be the Gibbs measure on \(\Lambda_n\) with \(J_e\) replaced by \(0\) for \(e\in S\). It depends on \((J_e)_{e\notin S}\) only, and \(\Gamma^S_n(f)=\Gamma_{n,J}(fW_J^{-1})/\Gamma_{n,J}(W_J^{-1})\). The functions \(fW_J^{-1}\) and \(W_J^{-1}\) are finite sums of products \(\sigma_A\) with coefficients that depend on \((J_e)_{e\in S}\). So \(\Gamma_n^S(f)\) converges in probability to \(\Gamma^S(f):=\Gamma_J(fW_J^{-1})/\Gamma_J(W_J^{-1})\). The limit is almost surely equal to a function of \((J_e)_{e\notin S}\). The DLR equations and the formula in the lemma follow from this definition.
\end{proof}

We now fix one of two settings. In the \emph{overlap setting} the assumptions are those of Theorem~\ref{th:one}(i), \(\bP\) also denotes the joint law there, and \(\gr\) is the graph on \(\HH\) whose edges are the \(\{u,v\}\in E(\HH)\) with \(q_u=q_v\). In the \emph{blue setting} \(J\) is i.i.d.\ with a law \(\nu\) which is not the point mass at \(0\), and \(\gr\) is the graph of the blue edges. In both settings the law of \(\gr\) is invariant under \(\theta\), and a cluster is a connected component of \(\gr\).

We attach to each site a \emph{label} that is constant on clusters and takes at most four values. In the overlap setting the label of \(u\) is \(q_u\). In the blue setting it is \(q_u\) if \(\nu\) charges both \((0,\infty)\) and \((-\infty,0)\), it is \((\sigma_u,\sigma'_u)\) if \(\nu((-\infty,0))=0\), and it is \((-1)^{x+y}(\sigma_u,\sigma'_u)\) with \(u=(x,y)\) if \(\nu((0,\infty))=0\). In the blue setting the following holds.
\begin{equation}\label{eq:label}
\parbox{0.83\textwidth}{If the two ends of an edge \(e\) have the same label, there is a compact set \(K\subset\R\setminus\{0\}\) with \(\nu(K)>0\) such that \(J_e\in K\) implies that both replicas satisfy \(e\).}
\end{equation}
Indeed, equal labels imply \(\sigma_e=\sigma'_e\). If \(\nu\) charges both half-lines, we take \(K\) in the half-line with the sign of \(\sigma_e\). In the other two cases \(\sigma_e\) has the sign of the couplings that are not \(0\). The set \(K\) can be chosen from two fixed sets \(K_+\subset(0,\infty)\) and \(K_-\subset(-\infty,0)\), of which only one is needed if \(\nu\) charges only one half-line.

For a finite set \(\Delta\subset\HH\) let \(E(\Delta)\) be the set of edges with at least one end in \(\Delta\).

\begin{lemma}[finite energy]\label{le:fin}
Let \(\Delta\subset\HH\) be finite and \(R<\infty\), and let \(H_R\) be the event that \(|J_e|\le R\) for all \(e\in E(\Delta)\).
\begin{enumerate}
\item[\textup{(i)}] In the overlap setting let \(D\) be an event that depends on \((J,\alpha,\alpha')\) and on the pair \((\sigma,\sigma')\) outside \(\Delta\). For every \(s\in\{-1,1\}^\Delta\),
\[
 \bP(D\cap\{q=s\text{ on }\Delta\})\ge c\,\bP(D\cap H_R).
\]
\item[\textup{(ii)}] In the blue setting let \(\ell\) be a choice of labels on \(\Delta\) and \(T\subset E(\Delta)\). Let \(D\) be an event that depends on the couplings and colours of the edges not in \(E(\Delta)\) and on the pair \((\sigma,\sigma')\) outside \(\Delta\). Suppose that on \(D\) the two ends of every edge in \(T\) have the same label, if the labels on \(\Delta\) are given by \(\ell\). Let \(G\) be the event that the labels on \(\Delta\) are given by \(\ell\) and that \(T\) is the set of the blue edges in \(E(\Delta)\). If \(R\ge R_0(\nu)\), then
\[
 \bP(D\cap G)\ge c\,\bP(D\cap H_R).
\]
\end{enumerate}
The constant \(c>0\) depends only on \(\beta\), \(R\), \(|\Delta|\) and, in \textup{(ii)}, on \(\nu\).
\end{lemma}
\begin{proof}
(i) Given \((J,\alpha,\alpha')\) and the pair outside \(\Delta\), the pair inside \(\Delta\) has the law \(\gamma_{\Delta,J}(\,\cdot\mid\sigma)\otimes\gamma_{\Delta,J}(\,\cdot\mid\sigma')\). On \(H_R\) each configuration of the pair has probability at least \((2^{-|\Delta|}e^{-2\beta R|E(\Delta)|})^2\).

(ii) Let \(S=E(\Delta)\), and write \(j=(J_e)_{e\in S}\) and \(|j|=\sum_{e\in S}|j_e|\). By Lemma~\ref{le:change}, given \((J_e)_{e\notin S}\) the law of \((j,\sigma,\sigma')\) is
\begin{equation}\label{eq:dens}
 \nu^{\otimes S}(dj)\,\Gamma^S(d\sigma)\,\Gamma^S(d\sigma')\;\frac{W_j(\sigma)W_j(\sigma')}{\Gamma^S(W_j)^2}.
\end{equation}
The density lies between \(e^{-4\beta|j|}\) and \(e^{4\beta|j|}\). Under \(\Gamma^S\) the spins in \(\Delta\) are independent fair signs, independent of the spins outside \(\Delta\), since all couplings that touch \(\Delta\) are \(0\). The colours of edges not in \(S\) depend only on their couplings and on spins outside \(\Delta\). Let \(m\) be the measure that we obtain from \(\bP\) if we replace the density in \eqref{eq:dens} by \(1\). Then \(D\) is independent of \(j\) and of the pair in \(\Delta\) under \(m\), and \(\bP(D\cap H_R)\le e^{4\beta R|S|}m(D)\).

For \(G\) we ask that the pair in \(\Delta\) is a certain one with the labels \(\ell\), that \(J_e\) is for every \(e\in T\) in the set \(K\) of \eqref{eq:label}, that \(|J_e|\le R\) for the other \(e\in S\), that the edges in \(T\) are blue, and that the others are not. Let \(R_0\) be such that \(K_\pm\subset[-R_0,R_0]\) and \(\nu([-R_0,R_0])>0\). Under \(m\), given \(D\) and everything outside, the conditions on the pair and on \(j\) have a probability bounded below by a positive constant. Given these, an edge in \(T\) is blue with probability \(1-r_e^2\ge1-e^{-4\beta\min\{|t|:t\in K\}}>0\), and any other edge is not blue with probability at least \(r_e^2\ge e^{-4\beta R}\). Since the density in \eqref{eq:dens} is at least \(e^{-4\beta R|S|}\) there, the claim follows.
\end{proof}

\subsection{Two facts on graphs}

\begin{lemma}\label{le:plane}
Let \(U\) be the closed upper half-plane \(\{y\ge0\}\), or the closure of \(\{y\geq0\}\setminus([-k,k]\times[0,k])\) for some \(k\ge1\). The boundary of \(U\) is a line that runs from left to right. Let \(\kappa\subset U\) be a simple curve that joins two points \(s_1,s_2\) of this line, and let \(b\notin\kappa\) be a point of the line strictly between \(s_1\) and \(s_2\). Then every connected subset of \(U\) that contains \(b\) and does not meet \(\kappa\) is bounded.
\end{lemma}
\begin{proof}
There is a homeomorphism of \(U\) onto \(\{y\ge0\}\) that keeps the order of the boundary line and maps bounded sets to bounded sets. (For the second choice, scale radially so that the box becomes the half-disc \(\{|z|\le1\}\) in complex notation, and apply \(z\mapsto z+1/z\).) So let \(U=\{y\ge0\}\). We close \(\kappa\) by the half-circle below the line from \(s_2\) to \(s_1\) and obtain a Jordan curve. The vertical half-line that starts at \(b\) and goes down meets it exactly once and crosses it there. So \(b\) is in the bounded component of the complement. A connected subset of \(U\) that contains \(b\) and does not meet \(\kappa\) does not meet the Jordan curve, so it stays in this component.
\end{proof}

The next lemma is the counting argument of Burton and Keane \cite{BK} in the form that we need.

\begin{lemma}\label{le:BK}
Let \(C\) be an infinite, connected, locally finite graph, \(V\) a finite set of its vertices, and \(\partial V\) the set of those vertices in \(V\) which have a neighbour outside \(V\). Let \(I_1,\dots,I_m\), \(m\ge1\), be disjoint finite connected subsets of \(V\setminus\partial V\) such that each \(C\setminus I_i\) has at least three infinite components. Then \(m\le|\partial V|-2\).
\end{lemma}
\begin{proof}
Contract each \(I_i\) to one vertex \(v_i\). The new graph is infinite, connected and locally finite, and the removal of \(v_i\) leaves at least three infinite components, because every other \(I_j\) lies in one component of \(C\setminus I_i\). Let \(\cT\) be a spanning tree of the new graph. The removal of \(v_i\) from \(\cT\) leaves finitely many components, and every infinite component of the graph without \(v_i\) is a union of some of them. So \(\cT\setminus v_i\) has at least three infinite components. Each of them contains a neighbour of \(v_i\), which is in the contracted set \(V\), and it contains vertices outside, since \(V\) is finite. So it contains a vertex of \(\partial V\). Let \(\cT'\) be the smallest subtree of \(\cT\) that contains \(\partial V\). It is finite, its leaves are in \(\partial V\), and each \(v_i\) has degree at least three in it. A finite tree with \(m\) vertices of degree at least three has at least \(m+2\) leaves.
\end{proof}

\section{Proof of Theorem~\ref{th:one}}\label{sec:one}

We treat both settings together. In (ii) we may assume that \(\nu\) is not the point mass at \(0\), since otherwise there are no blue edges. Suppose that
\[
 \bP(\text{there are at least two infinite clusters})>0 .
\]

\medskip\noindent\textbf{Step 1: two infinite clusters at the bottom row.} \emph{There is \(k\ge1\) such that the event
\[
 F=\{(-k,0)\text{ and }(k,0)\text{ are in different infinite clusters}\}
\]
has probability \(p_0:=\bP(F)>0\).}

Let \(B_k=[-k,k]\times[0,k]\), and choose \(k\ge1\) such that with positive probability \(B_k\) meets two different infinite clusters \(C_1\) and \(C_2\). Let \(\pi\) be the path that runs from \((-k,0)\) up the left side of \(B_k\), along its top and down its right side to \((k,0)\). It contains all sites of \(B_k\) with a neighbour outside \(B_k\), and two sites of \(\pi\) are adjacent only if they are consecutive on \(\pi\). For \(i=1,2\) take an infinite self-avoiding path in \(C_i\) that starts in \(B_k\). Let \(w_i\) be its last site in \(B_k\) and \(u_i\) the next site. Then \(w_1\ne w_2\), since the two clusters are disjoint. We name them so that \(w_1\) comes before \(w_2\) on \(\pi\). Let \(\ell_i\) be the label of \(C_i\). There are finitely many choices for \((w_i,u_i,\ell_i)_{i=1,2}\), so we can fix one that occurs with positive probability. Let \(\pi_1\) be the part of \(\pi\) from \((-k,0)\) to \(w_1\) and \(\pi_2\) the part from \(w_2\) to \((k,0)\). They are disjoint.

\emph{Blue setting.} Let \(D\) be the event that \(u_1\) and \(u_2\) have the labels \(\ell_1\) and \(\ell_2\) and are in different infinite components of the graph of the blue edges with both ends outside \(B_k\). It depends only on what is allowed in Lemma~\ref{le:fin}(ii) with \(\Delta=B_k\), and it has positive probability. Choose the labels \(\ell_1\) on \(\pi_1\), \(\ell_2\) on \(\pi_2\) and \(\ell_1\) elsewhere in \(B_k\), and let \(T\) consist of the edges of \(\pi_1\) and of \(\pi_2\) and of the edges \(\{w_1,u_1\}\) and \(\{w_2,u_2\}\). For large \(R\) we have \(\bP(D\cap H_R)>0\), so \(\bP(D\cap G)>0\). On \(D\cap G\) the cluster of \((-k,0)\) consists of \(\pi_1\) and of the component of \(u_1\) outside \(B_k\), and the cluster of \((k,0)\) consists of \(\pi_2\) and of the component of \(u_2\). So \(F\) occurs.

\emph{Overlap setting.} Here \(\ell_i\in\{-1,1\}\). Let \(O_i\) be the union of those components of \(\{u\notin B_k:q_u=\ell_i\}\) that contain a neighbour of \(w_i\). Let \(D\) be the event that \(u_i\) is in an infinite component of \(\{u\notin B_k:q_u=\ell_i\}\) for \(i=1,2\), and that \(O_1\cap O_2=\emptyset\). It depends only on the pair outside \(B_k\). It occurs in the situation above, since then \(O_i\subset C_i\), so it has positive probability. If \(\ell_1=\ell_2\), then \(w_1\) and \(w_2\) are not adjacent, because they can be in different clusters. Consider the pattern on \(B_k\) that is \(\ell_1\) on \(\pi_1\), \(\ell_2\) on \(\pi_2\) and \(-\ell_1\) on the rest of \(B_k\). By Lemma~\ref{le:fin}(i), with \(R\) large, \(D\) and this pattern occur together with positive probability. Then \((-k,0)\) is joined to infinity through \(\pi_1\) and \(u_1\), and \((k,0)\) through \(\pi_2\) and \(u_2\). We show that they are in different clusters. This is clear if \(\ell_1\ne\ell_2\).

Let \(\ell_1=\ell_2=\ell\), and suppose that a path with \(q=\ell\) joins \(\pi_1\) to \(\pi_2\). No site of \(\pi_1\) is adjacent to a site of \(\pi_2\), and \(q=-\ell\) at the other sites of \(B_k\). So a part of the path runs from a site \(s_1\in\pi_1\) to a site \(s_2\in\pi_2\) through sites outside \(B_k\) only. We may take it self-avoiding. Call it \(\kappa\), and let \(Q\) be the component of \(\{u\notin B_k:q_u=\ell\}\) that contains its inner sites. We show that \(Q\subset O_1\). If \(s_1=w_1\), this holds by definition. If \(s_1\ne w_1\), then \(w_1\) lies strictly between \(s_1\) and \(s_2\) on \(\pi\). On \(D\) there is an infinite path that starts with \(w_1\) and \(u_1\) and continues in \(O_1\). We apply Lemma~\ref{le:plane} with the second choice of \(U\), whose boundary line contains \(\pi\). All edges between sites outside \(B_k\) and all edges from \(\pi\) to these sites lie in \(U\). So the infinite path meets \(\kappa\), and it does so at a site, since edges of \(\HH\) meet only at common ends. This site is not \(s_1\) or \(s_2\), so it is in \(Q\cap O_1\), and \(Q\subset O_1\). In the same way \(Q\subset O_2\). This contradicts \(O_1\cap O_2=\emptyset\). So \(F\) occurs.

\medskip\noindent\textbf{Step 2: linearly many infinite clusters at the bottom row.} For \(h\ge0\) let \(N_{n,h}\) be the number of infinite clusters that meet \([-n,n]\times\{h\}\). Then
\begin{equation}\label{eq:N0}
 \bE N_{n,0}\ge p_0\Bigl\lfloor\frac{2n+1}{2k+1}\Bigr\rfloor .
\end{equation}

\emph{Claim. Let \(a<b<c\) be integers. If \((a,0)\) and \((c,0)\) are in the same cluster \(C\) and \((b,0)\) is in another cluster \(C'\), then \(C'\) is finite.} Join \((a,0)\) to \((c,0)\) by a self-avoiding path in \(C\). The cluster \(C'\), as a union of edges, is connected and does not meet this path. By Lemma~\ref{le:plane} with \(U=\{y\ge0\}\) it is bounded.

Divide \([-n,n]\) into \(\lfloor(2n+1)/(2k+1)\rfloor\) blocks of \(2k+1\) consecutive integers and a remainder. A block with centre \(s\) is \emph{good} if the translate of \(F\) by \((s,0)\) occurs. List from left to right the sites of \([-n,n]\times\{0\}\) that are in infinite clusters. By the claim the sites of each cluster are consecutive in this list. In a good block two different clusters occur, so the cluster changes inside it. Hence the number of clusters in the list is at least the number of good blocks. Each block is good with probability \(p_0\).

\medskip\noindent\textbf{Step 3: they persist at every height.} For all \(n\) and \(h\) we have \(N_{n,h}\ge N_{n,0}-2h\). Indeed, let \(C\) be an infinite cluster that meets \([-n,n]\times\{0\}\) but not \([-n,n]\times\{h\}\). Then \(h\ge1\), and \(C\) contains a path from the first set to a site outside \([-n,n]\times[0,h-1]\). The first site of the path outside this box is one of the \(2h\) sites \((\pm(n+1),y)\) with \(0\le y\le h-1\), and different clusters use different sites.

For integers \(x\), \(h\ge0\) and \(L\ge1\) let \(I_{x,h}=\{x+1,\dots,x+L\}\times\{h\}\). The expected number \(M_h\) of infinite clusters that meet \(I_{x,h}\) does not depend on \(x\). We cover \([-n,n]\times\{h\}\) by at most \((2n+1)/L+1\) such segments, use \eqref{eq:N0} and let \(n\to\infty\) with \(h\) and \(L\) fixed. This gives \(M_h\ge p_0L/(2k+1)\) for all \(h\ge0\). We fix \(L\ge9(2k+1)/p_0\). Then \(M_h\ge9\). Since at most \(L\) clusters meet \(I_{x,h}\),
\begin{equation}\label{eq:nine}
 \bP(\text{at least nine infinite clusters meet }I_{x,h})\ge\frac1L\qquad\text{for all }x\in\Z,\ h\ge0 .
\end{equation}

\medskip\noindent\textbf{Step 4: branching segments.} We call \(I_{x,h}\) \emph{branching} if it is contained in one cluster \(C\), its edges belong to \(\gr\), and \(C\setminus I_{x,h}\) has at least three infinite components. \emph{There is \(p_1>0\) such that}
\begin{equation}\label{eq:branch}
 \bP(I_{x,h}\text{ is branching})\ge p_1\qquad\text{for all }x\in\Z,\ h\ge0 .
\end{equation}

Let \(I=I_{x,h}\). By (H2) we can choose \(R\), independent of \(x\) and \(h\), such that \(|J_e|\le R\) for all \(e\in E(I)\) with probability at least \(1-1/(2L)\). In the blue setting we also take \(R\ge R_0\). With probability at least \(1/(2L)\) this holds and at least nine infinite clusters meet \(I\). There are at most four labels, so three of these clusters, \(C_1\), \(C_2\) and \(C_3\), have the same label \(\ell\). As in Step~1 each \(C_i\) contains an edge \(\{w_i,u_i\}\) with \(w_i\in I\) and \(u_i\notin I\) such that \(u_i\) is in an infinite component of \(C_i\setminus I\). The number of choices for \(\ell\) and \((w_i,u_i)_{i\le3}\) is bounded by a number that depends on \(L\) only. So for one of them the event \(D\cap H_R\) has a probability that is bounded below uniformly in \(x\) and \(h\), where \(D\) is the event that \(u_1,u_2,u_3\) have the label \(\ell\) and are in three different infinite components of the graph \(\gr\) without the sites in \(I\) and the edges in \(E(I)\).

In the overlap setting we apply Lemma~\ref{le:fin}(i) with \(\Delta=I\) and \(s=\ell\) on \(I\). Then \(I\) is contained in a cluster \(C\), which contains \(u_1,u_2,u_3\). In the blue setting we apply Lemma~\ref{le:fin}(ii) with the label \(\ell\) on \(I\), and with \(T\) consisting of the edges of the segment \(I\) and the three edges \(\{w_i,u_i\}\). Again \(I\) and \(u_1,u_2,u_3\) are in one cluster \(C\). In both cases the changes do not affect the components outside \(I\), so \(I\) is branching. The constant in Lemma~\ref{le:fin} does not depend on \(x\) and \(h\).

\medskip\noindent\textbf{Step 5: contradiction.} Let \(K\ge1\), let \(N\) be a multiple of \(L\), and let \(V=[1,N]\times[0,K]\). The sites of \(V\) with a neighbour in \(\HH\setminus V\) are those in the top row and in the first and last column, so there are at most \(N+2(K+1)\) of them. The segments \(I_{jL,h}\) with \(1\le j\le N/L-2\) and \(0\le h\le K-1\) are disjoint, and they do not contain any of these sites. We apply Lemma~\ref{le:BK} to each cluster \(C\) that contains branching segments of this family, with the set \(V\cap C\). The sets \(\partial(V\cap C)\) are disjoint for different clusters and consist of sites of \(V\) with a neighbour in \(\HH\setminus V\). So the number of branching segments in the family is at most \(N+2(K+1)\). With \eqref{eq:branch} we get
\[
 p_1\Bigl(\frac NL-2\Bigr)K\le N+2(K+1).
\]
Divide by \(N\) and let \(N\to\infty\). This gives \(p_1K\le L\) for every \(K\ge1\), which is false for large \(K\). This proves Theorem~\ref{th:one}.\qed

\begin{remark}
The bottom row is used twice. It makes infinite clusters separate each other, and no cluster can leave \(V\) through it, so the boundary of \(V\) that counts in Step~5 stays of order \(N\) when \(K\) grows. If one sees the picture from height \(h\) and averages over \(h\), one can, in the overlap setting, also obtain a translation-invariant limit on \(\Z^2\) and use the theorem of Burton and Keane there, as in \cite{PeiH}.
\end{remark}

\section{Proof of Theorem~\ref{th:main}}\label{sec:main}

\emph{Reduction to \(\alpha_J\).} Two independent samples of \(\Gamma_J=\frac12(\alpha_J+\fl\alpha_J)\) can be written as \(\varepsilon\sigma\) and \(\varepsilon'\sigma'\), where \((\sigma,\sigma')\) has the law \(\alpha_J\otimes\alpha_J\) and \(\varepsilon,\varepsilon'\) are independent fair signs. The signs do not change which edges are satisfied and which neighbours have the same overlap. So the law of the overlap clusters, as sets, and of the colours is the same under \(\Gamma_J\otimes\Gamma_J\) and under \(\alpha_J\otimes\alpha_J\).

\medskip\noindent\textbf{(a) implies (c), and (c) implies (b).} Let \(J\) be such that \(\alpha_J\ne\fl\alpha_J\), and apply Lemma~\ref{le:ex} to these two states. For some \(f\) the left side is positive. So under \(\alpha_J\otimes\fl\alpha_J\) there is with positive probability an infinite blue cluster on which the two configurations differ. If we reverse the second configuration, the colours do not change, and we see that under \(\alpha_J\otimes\alpha_J\) there is with positive probability an infinite blue cluster, with \(q=1\). By Lemma~\ref{le:tail} the probability that there is an infinite blue cluster is \(1\). This proves (c), and with probability \(1\) instead of positive probability. Blue clusters are contained in overlap clusters, so (c) implies (b).

\medskip\noindent\textbf{(b) implies (a).} Suppose that (a) does not hold. Then almost surely \(\alpha_J=\fl\alpha_J\), and under \(\alpha_J\otimes\alpha_J\) the pairs \((\sigma,\sigma')\) and \((-\sigma,\sigma')\) have the same law. So \(q\) and \(-q\) have the same law. If (b) holds, then for \(J\) in a set of positive probability there is an infinite overlap cluster with positive probability, so by symmetry one with \(q=1\) and one with \(q=-1\) with positive probability each. By Lemma~\ref{le:tail} both exist with probability \(1\). This contradicts Theorem~\ref{th:one}(i), applied to \(\alpha=\alpha'=\Gamma_J\), which is allowed since \(\Gamma_{\theta J}=\theta\Gamma_J\) almost surely.

\medskip\noindent\textbf{The number of infinite clusters.} If (a) holds, then almost surely there is an infinite blue cluster, hence an infinite overlap cluster, and there is at most one of each kind by Theorem~\ref{th:one}. Under \(\alpha_J\otimes\alpha_J\) the overlap on it is \(1\), since there is an infinite cluster with \(q=1\) with positive probability, hence with probability \(1\) by Lemma~\ref{le:tail}. If (a) does not hold, then (b) and (c) do not hold, so almost surely there is no infinite cluster.

\medskip\noindent\textbf{The limit in (d).} Let \(g(J)=\alpha_J(\sigma_0)^2\). This does not depend on the choice of \(\alpha_J\) in its flip orbit, so almost surely \(\alpha_J(\sigma_{(s,0)})^2=g(\theta^sJ)\), where \(\theta^s J\) is \(J\) seen from \((s,0)\). For even \(|A|\) we have \(\Gamma_J(\sigma_A)=\alpha_J(\sigma_A)\). Since \(\alpha_J\) is pure, it has short-range correlations \cite[Theorem~6.58]{FV}, and \(\alpha_J(\sigma_0\sigma_{(s,0)})-\alpha_J(\sigma_0)\alpha_J(\sigma_{(s,0)})\to0\) as \(s\to\infty\) for almost every \(J\). By dominated convergence
\[
 \E\bigl[\Gamma_J(\sigma_0\sigma_{(s,0)})^2\bigr]-\E\bigl[g(J)\,g(\theta^sJ)\bigr]\longrightarrow0 .
\]
The shift \(\theta\) is ergodic for i.i.d.\ couplings, so by the mean ergodic theorem the averages of \(\E[g(J)g(\theta^sJ)]\) over \(1\le s\le n\) converge to \((\E g)^2\).

\medskip\noindent\textbf{(d) implies (a).} If \(\alpha_J=\fl\alpha_J\) almost surely, then \(\alpha_J(\sigma_0)=0\) almost surely, and the limit in (d) is \(0\).

\medskip\noindent\textbf{(a) implies (d) if \(\nu\) is not a point mass.} Suppose that the limit in (d) is \(0\), so \(\alpha_J(\sigma_0)=0\) almost surely. Let \(S\) be a finite set of edges, let \(J'_e=J_e\) for \(e\notin S\), and let \((J'_e)_{e\in S}\) be independent of \(J\) with law \(\nu^{\otimes S}\). Then \(J'\) has the law of \(J\). Put \(X=\exp(\beta\sum_{e\in S}(J'_e-J_e)\sigma_e)\). By Lemma~\ref{le:change}, applied to \(J\) and to \(J'\) with the same \(\Gamma^S\), almost surely
\[
 \Gamma_{J'}(f)=\frac{\Gamma_J(fX)}{\Gamma_J(X)}\qquad\text{for all }f\text{ of finitely many spins.}
\]
Let \(\alpha^X(f)=\alpha_J(fX)/\alpha_J(X)\). Since \(X\) is an even function, \(\Gamma_J(X)=\alpha_J(X)=\fl\alpha_J(X)\), so \(\Gamma_{J'}=\frac12(\alpha^X+\fl{\alpha^X})\). The state \(\alpha^X\) is a Gibbs state for \(J'\), and it is absolutely continuous with respect to \(\alpha_J\), so it is trivial on the tail field. By \cite[Theorem~6.58]{FV} it is pure. The decomposition of a Gibbs state into pure states is unique, so \(\alpha^X\) is \(\alpha_{J'}\) or \(\fl\alpha_{J'}\). In both cases \(\alpha^X(\sigma_0)=0\) almost surely, that is, \(\alpha_J(\sigma_0X)=0\). With \(t_e=\tanh(\beta(J'_e-J_e))\) this reads
\begin{equation}\label{eq:exp}
 \sum_{S'\subset S}\ \prod_{e\in S'}t_e\ \alpha_J\Bigl(\sigma_0\prod_{e\in S'}\sigma_e\Bigr)=0\qquad\text{almost surely.}
\end{equation}
We show by induction on \(|S|\) that \(\alpha_J(\sigma_0\prod_{e\in S}\sigma_e)=0\) almost surely. For \(S=\emptyset\) this is the assumption. In the induction step all terms in \eqref{eq:exp} with \(S'\ne S\) vanish. Since \(\nu\) is not a point mass, for every \(J\) the conditional probability that \(J'_e\neq J_e\) for all \(e\in S\) is positive. On this event \(\prod_{e\in S}t_e\ne0\), so \(\alpha_J(\sigma_0\prod_{e\in S}\sigma_e)=0\) for almost every \(J\).

Let \(A\subset\HH\) be finite with \(|A|\) odd. Since \(\HH\) is connected, there is a finite set \(S\) of edges in which exactly the sites of the symmetric difference \(A\,\triangle\,\{0\}\), whose number is even, have odd degree. Then \(\sigma_0\prod_{e\in S}\sigma_e=\sigma_A\). So almost surely \(\alpha_J(\sigma_A)=0\) for all \(A\) with \(|A|\) odd, and \(\alpha_J=\fl\alpha_J\).

\medskip\noindent\textbf{(a) implies (d) if \(\nu\) is a point mass.} Let \(\nu\) be the point mass at \(c\). If \(c=0\), then (a) does not hold. Let \(c>0\), and let \(\mu^+\) be the limit of the Gibbs states in \([-n,n]\times[0,n]\) with plus spins at the sides and at the top. It exists, is pure and is invariant under \(\theta\) \cite[Chapters~3 and~6]{FV}. By \cite[Corollary~3]{PeiH} it is a mixture of \(\alpha_J\) and \(\fl\alpha_J\), so it is one of them. Suppose that (a) holds. Then \(\mu^+\ne\fl{\mu^+}\). Since \(\fl{\mu^+}\) is stochastically dominated by \(\mu^+\), there is a site \(u\) with \(\mu^+(\sigma_u)>0\). By the inequalities of Griffiths, Kelly and Sherman \cite[Chapter~3]{FV}, \(\mu^+(\sigma_0)\ge\mu^+(\sigma_0\sigma_u)\,\mu^+(\sigma_u)>0\). Here \(\mu^+(\sigma_0\sigma_u)\ge\tanh(\beta c)^d>0\), where \(d\) is the distance of \(0\) and \(u\), by the same inequalities, if we keep only the couplings on a shortest path. So \(\E[\alpha_J(\sigma_0)^2]>0\). If \(c<0\), we reverse the spins at all \((x,y)\) with \(x+y\) odd. This maps the Gibbs states and the pure states for \(c\) onto those for \(|c|\), commutes with the global flip, and maps the flip orbit of \(\alpha_J\), which is invariant under \(\theta\), to a flip orbit of pure states which is invariant under \(\theta\). By \cite[Corollary~3]{PeiH} for \(|c|\), applied to the equal mixture of its elements, this is the orbit in \eqref{eq:pair} for \(|c|\). So (a) and \(\alpha_J(\sigma_0)^2\) are the same for \(c\) and for \(|c|\). This completes the proof of Theorem~\ref{th:main}.\qed

\begin{proof}[Proof of Corollary~\ref{co:finite}]
The probability of \(\{0\leftrightarrow r\}\) given \(J\) and the pair is a bounded function of finitely many spins and couplings, and \(\Gamma_{n,J}(f)\to\Gamma_J(f)\) in probability for all \(f\) of finitely many spins. So \(\bP_n(0\leftrightarrow r)\to\bP(0\leftrightarrow r)\) as \(n\to\infty\). This decreases to \(\vartheta=\bP(0\text{ is in an infinite cluster})\) as \(r\to\infty\). If \(\vartheta>0\), then (b) or (c) holds, hence (a). For the lower bound take \(S=\{0\}\) and \(f=\sigma_0\) in Lemma~\ref{le:ex} with \(\alpha=\alpha_J\) and \(\alpha'=\fl\alpha_J\). As above this gives
\[
 |\alpha_J(\sigma_0)|\le(\alpha_J\otimes\alpha_J)(0\text{ is in an infinite blue cluster}),
\]
and \(\vartheta\ge\E|\alpha_J(\sigma_0)|\) for blue clusters. If (a) holds, then (d) holds and \(\E|\alpha_J(\sigma_0)|>0\).
\end{proof}

\section{Remarks}\label{sec:rem}

\emph{Other clusters.} Consider the edges that are occupied in both of two FK configurations \cite{NS07,MNS}. Given the two replicas, an edge that is satisfied by a replica is occupied in its configuration with probability \(1-r_e\), independently for the edges and the replicas. The doubly occupied edges form clusters that are contained in overlap clusters. So if these clusters percolate in the half-plane, then (a) holds. Percolation with a unique largest cluster is called sufficient and probably necessary for order in \cite[Section~V]{MNS2}. We do not know whether (a) implies that they percolate in the half-plane. The exchange in Lemma~\ref{le:ex} does not preserve the weights of the edges that are not occupied twice.

\emph{The full plane.} On \(\Z^2\) Lemma~\ref{le:ex} still shows that a pure state \(\alpha\ne\fl\alpha\) gives an infinite blue cluster. For the converse one would have to exclude that an infinite cluster with \(q=1\) and one with \(q=-1\) coexist. Translation invariance and finite energy are not sufficient for this in general \cite{HM}. In the half-plane the bottom row replaces the missing argument.

\emph{Slabs.} Planarity is used in Lemma~\ref{le:plane}. We claim nothing for \(\HH\times\{1,\dots,m\}\) or for lattices with crossing edges.

\emph{Hypotheses in Theorem~\ref{th:one}.} Condition (H2) is used to make \(p_1\) independent of the height, and (i) is false without it. The following example is from \cite[Section~5]{PeiH}. Let the horizontal couplings be \(0\), and let the coupling of \(\{(x,y),(x,y+1)\}\) be \(y+1\). Each column has two pure states, since \(\prod_y\tanh(\beta(y+1))>0\). Let the columns be independent, each in the equal mixture of its two pure states, for \(\alpha\) and for \(\alpha'\). Then \(q\) is constant on each column with positive probability, with either sign, and independently for different columns. So there are infinitely many columns of each sign on which \(q\) is constant, and they separate infinitely many infinite clusters.

\section*{AI assistance}
AI tools were used to find the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}